\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,booktabs}
\definecolor{ink}{HTML}{194560}
\definecolor{rust}{HTML}{974626}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Primes in every reduced class for a majority of moduli beyond the square root},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\PP}{\mathbb P}
\newcommand{\LL}{\mathcal L}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\F}{\mathcal F}
\newcommand{\D}{\mathcal D}
\newcommand{\U}{\mathcal U}
\newcommand{\RR}{\mathcal R}
\newcommand{\Proj}{\mathcal P}
\newcommand{\E}{\mathcal E}
\newcommand{\J}{\mathcal J}

\begin{document}
\begin{center}
{\LARGE\bfseries Primes in every reduced class for a majority\\[3pt]
of moduli beyond the square root\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $Y=X^{0.50001}$. For more than half of the integers
$l\in(Y/2,Y]$ we obtain
\[
  \frac{1399}{1400}<
     \frac{\varphi(l)\log X}{|I|}
       \#\{p\in I:p\text{ prime},\ p\equiv a\bmod l\}
                         <\frac{201}{200}
\]
simultaneously for all reduced classes $a\bmod l$ and all
intervals $I\subset[0,X]$ of length at least $X/(\log X)^B$.
With the bounds $540/541$ and $101/100$ the conclusion holds for
more than $51\%$ of all integers in $(Y/2,Y]$. Here $B>0$ is fixed and $X$ is
sufficiently large in terms of $B$.

The proof uses Maynard's estimates for products and a bilinear
estimate near the square root from an earlier preprint of the
author. We transfer the discrepancy for primes to products of
five primes with all ten pair products small. This gives a
minorant. To obtain a majorant we group two of the five primes
and distribute a fixed weight among the ten choices of the pair.
The cost is an integral over products of four primes.
The two weights have arbitrary logarithmic savings on average over
the prescribed moduli. The relative errors for primes are fixed.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.22em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{How often do all the classes give the right count?}\label{sec:problem}

If $l$ is just larger than $\sqrt X$, the expected number of primes
between $X/2$ and $X$ in a reduced class modulo $l$ is still large.
Can we keep the count in \emph{every} such class within
half a per cent of this expectation for more than half of
the moduli in a dyadic interval?

Write $\PP$ for the primes and set
\[
  \pi(I;l,a)=\#\{p\in I\cap\PP:p\equiv a\bmod l\},\qquad
  \LL=\log X .
\]
Intervals in this paper are half-open on the left. Fix $B>0$.
Call a modulus $l$ good for the pair $(a_-,a_+)$ if
\begin{equation}\label{eq:prime}
          a_-<
         \frac{\varphi(l)\LL}{|I|}\pi(I;l,a)<a_+
\end{equation}
whenever $(a,l)=1$ and $I\subset[0,X]$ has length at least
$X\LL^{-B}$. Here $|I|$ denotes length and $\varphi$ is Euler's
totient. The class and both endpoints may be chosen after $l$.

\begin{thm}\label{th:main}
Let $Y=X^{0.50001}$. For each of the following two rows there
is an explicit family $\U\subset(Y/\LL,Y]\cap\Z$ with
\[
   \liminf_{X\to\infty}
     \frac{\#(\U\cap(cY,Y])}{(1-c)Y}
                       >d_0
                 \qquad(0\le c<1\text{ fixed}),
\]
such that at most $O_{A,B}(Y\LL^{-A})$ members fail to be
good for $(a_-,a_+)$, for every fixed $A>0$.
\begin{equation}\label{eq:rows}
\begin{array}{c|ccc}
          & a_- & a_+ & d_0\\\hline
  1       & 540/541 & 101/100 & 0.511\\
  2       & 1399/1400 & 201/200 & 0.5002
\end{array}
\end{equation}
\end{thm}

For instance, take $c=1/2$. For all sufficiently large $X$, more
than half of the moduli in this interval have at least
$(1399/1400)X/(2\varphi(l)\LL)$ primes in \emph{each} reduced
class in $(X/2,X]$, and no class has as many as
$1.005 X/(2\varphi(l)\LL)$. All these moduli exceed $\sqrt X$.
The theorem gives no threshold for $X$, owing in particular to
Siegel--Walfisz estimates. It gives no proportion among prime moduli.

\subsect{Where a loss is allowed}
The Elliott--Halberstam conjecture \cite{EH} would give
the corresponding asymptotic formula, with arbitrary logarithmic
savings, for almost all moduli at each fixed level below $1$.
The Bombieri--Vinogradov theorem \cite{Bomb,Vino,IK} gives such
control below the square root with a logarithmic margin.
With a reduced class chosen separately for each modulus an earlier
preprint \cite[Theorems 1.1 and 1.3]{Div} gives the full logarithmic
savings on an explicit family of lower density greater than $0.43$
at the level used here. We retain that family in the range
$Y/\LL<l\le Y$ and relax the error on additional moduli.
The density estimates here and in the earlier result are
lower bounds. We need no upper bounds on these densities.

There is a substantial literature on what happens above the
square root if the class is fixed. See, for instance,
Bombieri, Friedlander and Iwaniec \cite{BFI,BFIerr} and Maynard
\cite{MayI}. Karalis and Cleveland \cite[Theorem 1.1]{KC}
announce a relative error $O((\log X)^{-1/2+\eps})$ for each
fixed nonzero class for almost all moduli up to $X^{1-\eps}$.
For majorants and minorants averaged over moduli with the
class fixed see Baker and Harman \cite{BH} and Li
\cite[Theorem 2.1]{LiH}. Li \cite[Theorem 1.1]{LiS} also
gives a minorant for smooth moduli. A bound for the number
of exceptions for each fixed class
need not control their union over the reduced classes.

Maynard \cite[Theorem 1.1]{May} takes the full maximum. For
certain ranges of two factors of the modulus he obtains a bound
on the sum of the errors involving the excess over exponent
$1/2$. His Theorem 1.2 obtains arbitrary logarithmic savings
with a restriction on how the classes vary. His Theorem 1.3
obtains the full maximum for a minorant of mass at least
$\pi(X)/8$ with two prescribed factors of the modulus. The
divisors required for our larger mass are more restrictive.
For other families with the full maximum see Myung
\cite[Theorems 1.4, 1.6 and 1.7]{Myung} and \cite{Bal}.
We use two results from \cite{Div}, namely Proposition 2.2
near the centre of the bilinear range and Theorem 1.3 on
the family already treated there. The dependence on these
preprints is part of the proof.

\subsect{An example of the two weights}
Think of five distinct primes whose logarithms to base $X$ are
close to $1/5$, with product in $(X/2,X]$. Suppose we can
estimate convolutions of two general sequences when the shorter
factor has exponent between $0.42$ and $0.50$. No grouping of
the five primes gives such a convolution. Two exponents add to
about $0.40$ and three to about $0.60$.

We use the logarithm for Dirichlet convolution to isolate this
configuration. Its coefficient is $5!/5=24$. Subtracting $24$
times the indicator of the remaining products of five primes
from the prime indicator gives a weight which we can distribute.
The subtraction supplies the lower bound. For an upper bound,
mark three of the primes and replace the other two by a single
integer with no small prime factor. The integer can itself be
prime, at a cost that we shall measure. If it is the product of
the two original primes there are ten choices of markings.
Adding $24/10$ times the second weight cancels the subtraction
provided that the ten markings have total weight ten.

At exactly equal exponents the markings will all have weight one.
Away from equality the freedom to redistribute the ten units of
weight is useful. Equal weights throughout give a less favourable
integral for the upper bound. We exploit the fact that a marking
exposes the product of the hidden pair and also all three products
of pairs disjoint from it. Moving weight between disjoint pairs
preserves the sum exactly.

This argument is related to the use of decompositions and
regroupings in prime-producing sieves. Ford and Maynard
\cite[\S4.6]{FM} discuss the role of information on products
involving several smooth factors beyond the two types of estimates
in their general theory. Here a bound for three smooth factors
is essential. Vahedi \cite[Theorems 1.1 and 1.7]{Vahedi}
studies the geometry of the avoiding sets in a related sieve
and uses identities of constant sum over the ten pairs of
five coordinates. We explain the different information available
for our pair weights in Section~\ref{sec:pairs}.

In Section~\ref{sec:five} we show why this is enough
to leave precisely the five-prime configurations relevant to our
calculation. The actual coefficients must also satisfy the
Siegel--Walfisz condition where it is used. Section~\ref{sec:cut}
checks it after the required separations.

\section{Two weights with arbitrary logarithmic savings}\label{sec:weights}

Write $P^+(n),P^-(n)$ for the largest and smallest prime
factor of $n$, with $P^+(1)=1$ and $P^-(1)=\infty$.
For $(a,l)=1$ let
\[
  I_l(n)=\ind_{n\equiv a\bmod l},\qquad
  J_l(n)=\frac{\ind_{(n,l)=1}}{\varphi(l)},\qquad
  \Delta_l=I_l-J_l.
\]
At a divisor of $l$ use the projected class. For a finitely
supported sequence $f$ put
\[
   \E(f;l)=\max_{(a,l)=1}\abs{\sum_n f(n)\Delta_l(n)} .
\]
When a maximum also ranges over intervals we take the two
maxima jointly. Write $\tau(n)$ for the number of divisors,
$*$ for Dirichlet convolution and $\log_X v=(\log v)/\LL$.

\subsect{What to require of the modulus}
Let $0<\delta\le 0.000225$ and $Y=X^{1/2+\delta}$ for now.
Fix a real number $\theta$ with $2/5<\theta\le 3/7$. Put
\begin{equation}\label{eq:thresholds}
  g=1-2\theta,\qquad h=1-3\theta/2,\qquad b=(3\theta-1)/2.
\end{equation}
We will use products of two sequences on the exponent interval
$[\theta,1-\theta]$, a smooth factor of exponent at least $h$,
or three smooth factors with remaining exponent at most $b$.

Fix a margin $\kappa>0$. Let $\F_\theta$ consist of the integers
$Y/\LL<l\le Y$ having three divisors $V,W,R_*$ with exponents
$v,w,r$ in base $X$ as follows, where each strict inequality is
to hold with a gap of at least $\kappa$.
\begin{align}
  \delta(1+1/\sigma)<v&<\frac{1/2}{2s+1+c_s},
                                       \label{eq:v}\\
     1/2-\theta+3\delta<w&<1/10-3\delta,\label{eq:w}\\
        b+4\delta<r&<3/2-3\theta-5\delta .\label{eq:r}
\end{align}
Use any one column of the table from \cite[(1.5)]{Div} in
\eqref{eq:v}.
\begin{equation}\label{eq:table}
  \begin{array}{c|rrrr}
   s&6&8&10&12\\\hline
   \sigma&0.0032&0.0073&0.0100&0.0110\\
   c_s&0.20&0.54&0.90&1.17
  \end{array}
\end{equation}
There is no joint factorisation condition on the three divisors.
One may use a different factorisation of $l$ in each estimate.

For example, at $\delta=10^{-5}$ and $\theta=0.42$, take
$v=0.01$, $w=0.09$ and $r=0.15$, allowing small perturbations.
The first two divisors handle the bilinear interval down to
$0.42$. The third handles a smooth factor down to $0.37$ or
three smooth factors with a remaining product of exponent
up to $0.13$.

\subsect{The exceptional products}
Let $\RR$ be the set of products of five distinct primes
$p_i>X^g$ for which $p_ip_j<X^\theta$ whenever $i\ne j$.
Fix $C>0$ and let $\J_C=(X\LL^{-C},X]$. We call a bounded
weight $f$ distributed on $\F_\theta$ if, for every fixed
$A,C>0$,
\begin{equation}\label{eq:dist}
       \sum_{l\in\F_\theta}\max_{I\subset\J_C}
                 \E(f\ind_I;l)\ll_{A,C} X\LL^{-A}.
\end{equation}
The weights may depend on $X$. All implied constants may
also depend on $\theta,\delta,\kappa$ and the fixed functions
and exponents used to define the weights.

Define
\[
  t=35(\theta-2/5),\quad C_0=\frac{390625}{144\cdot35^4},\quad
  C_1=\frac{8280933433}{4480842240000},\quad
  C_2=\frac{10412017}{1049760000}.
\]
Thus $0<t\le1$. The next result gives smaller losses for
bilinear ranges starting closer to $2/5$.

\begin{thm}\label{th:weights}
For the family \eqref{eq:v}--\eqref{eq:r} the minorant
$\rho^-=\ind_{\PP}-24\ind_{\RR}$ is distributed. There is also
a distributed majorant $\rho^+\ge\ind_{\PP}$ on $(0,X]$.
For every fixed $B>0$, $C>B$ and all $I\subset\J_C$
with $|I|\ge X\LL^{-B}/2$, uniformly for $l\in\F_\theta$,
\begin{equation}\label{eq:masses}
   \frac{\LL}{|I|}\sum_{\substack{n\in I\\(n,l)=1}}\rho^\pm(n)
              = 1\pm C^\pm+o(1),
\end{equation}
where the constants in \eqref{eq:costminus} and
\eqref{eq:costplus}, with the choice \eqref{eq:nodes}, satisfy
\begin{align}
  0\le C^-&\le t^4((1-t)C_0+t C_1),\label{eq:minusmass}\\
  0\le C^+&\le t^3(1+(1-t)/10)C_2.\label{eq:plusmass}
\end{align}
\end{thm}

The powers four and three describe the dependence on the
endpoint $\theta$. At fixed $\delta$, condition \eqref{eq:w}
requires $\theta>2/5+6\delta$. Taking $X$ large with this
level fixed does not make these losses tend to zero.
In particular, on $\F_\theta$ the bound \eqref{eq:dist} for
the primes themselves is equivalent to the same bound for
$\ind_{\RR}$. This follows by subtraction and the triangle
inequality, with the factor $24$ in both comparisons.

\begin{cor}\label{cor:good}
For row 1 of \eqref{eq:rows}, all but $O_{A,B}(Y\LL^{-A})$
members of $\F_\theta$ are good, for every $A>0$ and $B>0$.
The same holds for row 2 if $\theta\le0.422531$.
\end{cor}
\begin{proof}
Both upper bounds in \eqref{eq:minusmass} and \eqref{eq:plusmass}
are increasing in $t$. At $t=1$ they are strictly less than
$1/541$ and $1/100$, respectively. At
$t=35(0.422531-2/5)=157717/200000$ they are strictly less
than $1/1400$ and $1/200$, by direct substitution.
Use $C=B+3$ and discard moduli with either maximum
in \eqref{eq:dist} exceeding $X/(Y\LL^{B+2})$.
Taking the saving exponent there to be $A+B+3$ suffices.
For a remaining $l$ and $|I|\ge X\LL^{-B}$, use the two
weights on $I\cap\J_C$. Their discrepancy errors are
$O(1/\LL)$ relative to $|I|/(\varphi(l)\LL)$.
The omitted segment contains at most $X\LL^{-C}/l+1$
integers in the class and has length at most $|I|\LL^{-3}$.
Both changes are negligible in \eqref{eq:prime}.
\end{proof}

Sections~\ref{sec:products}--\ref{sec:choice} prove
Theorem~\ref{th:weights}. The proof of Theorem~\ref{th:main}
in Sections~\ref{sec:div} and~\ref{sec:count} uses a finite
set of values of $\theta$, choosing one for each modulus whenever
possible. This choice precedes the choice of class and interval.

\section{Products of two sequences}\label{sec:products}

Use $n\sim N$ to mean $N<n\le 2N$. A sequence on $n\sim N$
is divisor bounded if its absolute value is $\ll\tau(n)^D$
for a fixed $D$. The Siegel--Walfisz condition used here is
\begin{equation}\label{eq:sw}
 \abs{\sum_{(n,d)=1}\alpha_n\Delta_v(n)}
          \ll_E N\tau(d)^{D'}(\log N)^{-E}
\end{equation}
for every $E>0$, all $d,v\ge1$ and all reduced classes modulo
$v$, for some fixed $D'$. The powers in the divisor bounds
are independent of the requested savings.

Take $NM=x$ with $X\LL^{-C}\le x\le 2X$, for any fixed $C$.
The change between exponents in bases $x$ and $X$ on all the
scales below is $O_C(\log\LL/\LL)$. We may fix witnesses to
\eqref{eq:v}--\eqref{eq:r} for each modulus, split them and their
complements into dyadic intervals, and omit unused conditions in
a sum of nonnegative discrepancies. The number of choices of
intervals is a fixed power of $\LL$ at most.

\begin{lem}\label{lem:ii}
There is a constant $\xi>0$, depending on the fixed parameters
in \eqref{eq:v}--\eqref{eq:r}, such that if
$\theta-\xi\le \log_x N\le1/2$, and $\alpha,\beta$ on
$n\sim N,m\sim M$ are divisor bounded with $\alpha$ satisfying
\eqref{eq:sw}, then for every $A>0$
\[
           \sum_{l\in\F_\theta}\E(\alpha*\beta;l)
                         \ll_{A,C} x\LL^{-A}.
\]
\end{lem}

\begin{proof}
Put $\nu=\log_x N$. Take small positive constants $\xi,\eta$,
with $\xi<\min(\theta-2/5,\kappa)/4$.
For $\nu\le1/2-3\delta-\eta$ use $W$ as the second factor
of the modulus. With the two scales denoted by $Q,R$, we have
$\log_x(QR)=1/2+\delta+o(1)$ and $\log_x R=w+o(1)$.
Maynard \cite[Proposition 5.1]{May} applies because, with fixed gaps,
\[
  6\delta<w<1/10-3\delta,\qquad
  1/2+3\delta-w<\nu<1/2-3\delta .
\]
Here and below we take his parameter for the logarithmic saving
large enough to cover the coefficient bounds as well.

\subsect{The central interval}
For $\nu\ge1/2-3\delta-\eta$ only $V$ is needed. We include
the passage to the particular kernel of \cite[Proposition 2.2]{Div}
to specify precisely what this step requires.
Discard moduli for which the product of the full prime powers
$p^j\Vert l$ with $j\ge2$ exceeds $x^\eta$.
They have a square divisor $d^2$ with $d>x^{\eta/3}$,
so there are $O(Yx^{-\eta/3})$ of them. The bound
$x^{o(1)}(x/l+1)$ for each discrepancy suffices here.

For the other moduli let $t$ be the product of primes of $V$
occurring just once in $l$. Thus $l=qt$, $(q,t)=1$, $t$ is
squarefree and $v-\eta-o(1)\le\log_x t\le v+o(1)$. Write
$C_r=\prod_{p\mid r}(I_p-J_p)$. Expanding at the primes of $t$ gives
\begin{equation}\label{eq:peel}
              \Delta_l=J_t\Delta_q+
                 \sum_{\substack{rh=t\\r>1}}J_h I_q C_r .
\end{equation}
In this proof $r$ in a factorisation of $t$ is an integer,
independent of the exponent in \eqref{eq:r}.

For $qr\ge x^{1/2-\eta}$ take $q\sim Q$ and $r\sim R$,
and set
\[
  \beta_0=\log_x R,\qquad
  \delta'=\log_x(QR)-1/2,\qquad u=\max(0,\delta'/\beta_0).
\]
Since $h\le x^{\delta+\eta+o(1)}$, we have
\[
   v-\delta-2\eta-o(1)\le\beta_0\le v+o(1),
       \qquad -\eta-o(1)\le\delta'\le\delta+o(1).
\]
By \eqref{eq:v}, choosing $\eta$ sufficiently small gives
$u\le\sigma$, $R^{2s+c_s}\le q\le R^{D_0'}$ for fixed $D_0'$ and
$\eta/\beta_0<0.001\sigma$. The exponents in base $R$ of $N/q$
and $M/q$ are
\[
  1+(\nu-1/2-\delta')/\beta_0+o(1),\qquad
  1+(1/2-\nu-\delta')/\beta_0+o(1).
\]
They lie respectively in $[1-4.1\sigma,1+0.005\sigma]$
and $[1-4.1\sigma,1+3.06\sigma-u]$, as required by that
proposition. Indeed $\delta/\beta_0<\sigma$ by the lower
inequality of \eqref{eq:v} and the fixed margin.

Fix $h,q$. The condition $(mn,h)=1$ can be imposed separately
on $\alpha,\beta$. For each $r$ the class modulo $q$, the class
modulo $r$ and the phase taking the absolute value may all
depend on $r$. The proposition bounds the sum with kernel
$I_q C_r$ by $x^{o(1)}\sqrt x\,R^{1-u-0.005\sigma}$,
where the first factor accounts for the two coefficient bounds.
After summing over $q$ and over $h$ with weight $1/\varphi(h)$
the cost is at most
\[
           x^{1+o(1)}x^{\delta'} R^{-u-0.005\sigma},
\]
a power saving.

\subsect{The smaller moduli in the expansion}
For $qr<x^{1/2-\eta}$ use
\[
       I_q C_r=\sum_{ij=r}\mu(i)J_i\Delta_{qj}\qquad(r>1).
\]
Indeed the averages cancel by $\sum_{i\mid r}\mu(i)=0$.
With $h,i$ fixed, impose coprimality to $hi$ on the convolution
and take out the factor $1/\varphi(hi)$. Each $v'=qj$ occurs
at most $\tau(v')$ times. The estimate needed here, also for
$J_t\Delta_q$ since $v-\delta>\eta$, is
\begin{equation}\label{eq:small}
 \sum_{v'\le x^{1/2-\eta}}\tau(v')\E((\alpha*\beta)
                        \ind_{(\cdot,k)=1};v')
         \ll_{A,\eta} \tau(k)^{D_1} x\LL^{-A}.
\end{equation}
This suffices since
$\sum_{h,i\le x}\tau(hi)^{D_1}/\varphi(hi)\ll\LL^{O(1)}$.

For clarity, \eqref{eq:small} is the convolution estimate
of \cite[(7.4)]{Bal}. Omit the weight $\tau(v')$ first.
Expand in nonprincipal characters of conductor $d>1$ and
write $v'=ed$. With $\alpha,\beta$ each restricted to integers
coprime to $ek$, sum the absolute values of the products of
their two character sums over primitive characters modulo $d$,
with weight at most $1/(\varphi(e)\varphi(d))$.
For $d\le\LL^H$ use \eqref{eq:sw} on the first sum and a trivial
bound on the second, taking $E$ sufficiently large in terms of
$H,A$. For fixed $e$ and $d\sim T$ above this cutoff,
Cauchy--Schwarz and the multiplicative large sieve
\cite[Chapter 7]{IK} bound the sum before $1/\varphi(e)$ by
\[
 \ll\frac{\LL^{O(1)}}{T}\big((T^2+N)N(T^2+M)M\big)^{1/2}
 \ll\LL^{O(1)}(T\sqrt x+x/T+\sqrt{xN}+\sqrt{xM}).
\]
Choose $H$ large in terms of the desired saving. Restoring
$\tau(v')$ costs only powers of $\LL$ and a doubling of the
required saving, by Cauchy--Schwarz between the unweighted
sum and the same sum with $\tau(v')^2$. The latter is
$\ll x\LL^{O(1)}$ by the elementary moment bound in
Lemma~\ref{lem:moment} below. This proves \eqref{eq:small}
and completes the proof.
\end{proof}

\section{One or three smooth factors}\label{sec:smooth}

A smooth factor of scale $N$ has weight $\psi(n/N)$ with
$\psi$ supported on $[1,2]$, satisfying
\[
           \norm{\psi^{(j)}}_\infty
                  \ll ((j+1)\LL)^{D j}\quad(j\ge0)
\]
for a fixed $D$. We first give the estimate used when there
is just one such factor. The class may vary on both factors
of the modulus.

\begin{lem}\label{lem:one}
Let $MN=x$, $M,D_0,R\ge1$ and $2\le N\le Z=D_0R\le x$.
Let $\alpha$ be divisor bounded on $m\sim M$ and let
$\psi_N(n)=\psi(n/N)$ be smooth as above, with $\LL\asymp\log x$.
For any $\eps>0$,
\begin{equation}\label{eq:one}
 \sum_{d\sim D_0}\sum_{r\sim R}\E(\alpha*\psi_N;dr)
       \ll_\eps x^{1+\eps}
          \left(\frac{D_0}{N}+\frac{Z^3}{xN\sqrt{D_0}}\right)^{1/2}.
\end{equation}
\end{lem}

\begin{proof}
Put $e_c(z)=\exp(2\pi iz/c)$, and
$\widehat\psi(t)=\int\psi(y)e^{-2\pi ity}\dd y$.
Fix a maximizing class $a_{d,r}$ and a phase for each pair.
Inclusion-exclusion gives for $q=dr$
\[
   \frac1{\varphi(q)}\sum_{(n,q)=1}\psi_N(n)
      =\frac Nq\widehat\psi(0)+O(x^{o(1)}/q).
\]
The main term cancels the zero mode from Poisson summation in
$n$ when $(m,q)=1$. The total error $Mx^{o(1)}$ is admissible.
For small fixed $\zeta>0$ put $H=(Z/N)x^\zeta$. By the
derivative bounds, up to negligible tails it remains to bound
\[
 \frac NZ\sum_{d\sim D_0}\sum_{m\sim M}\alpha_m
       \sum_{\substack{r\sim R\\(m,dr)=1}}
       \sum_{0<|h|\le H} b_{d,r,h}\,
                        e_{dr}(a_{d,r}h\overline m),
        \qquad |b_{d,r,h}|\ll1 ,
\]
where the bar denotes a multiplicative inverse. Apply
Cauchy--Schwarz in $(d,m)$ and majorise the $m$-interval
in the second moment by a fixed smooth weight $W(m/M)$
of compact support in $(0,\infty)$. The square is at most
\begin{equation}\label{eq:cauchy}
     \ll x^{o(1)}(N/Z)^2 D_0 M\sum_{d\sim D_0} T_d ,
\end{equation}
where $T_d$ sums the squared absolute value of the two inner
sums over $m$ with weight $W(m/M)$.

Write $r,s$ for the two indices, $h,k$ for the two frequencies,
$g_0=(r,s)$, $u=r/g_0$, $v=s/g_0$. The phase now has modulus
$\ell=d g_0 u v$ and numerator $A\overline m$, where
$A=a_{d,r}h v-a_{d,s}k u$. The unit condition is $(m,\ell)=1$,
even when $d,r,s$ have common factors. A second Poisson summation
gives
\[
 \sum_{(m,\ell)=1}W(m/M)e_\ell(A\overline m)
       \ll x^{o(1)}\left(\frac M\ell(A,\ell)+\sqrt\ell\right).
\]
The zero frequency uses the Ramanujan sum. For nonzero
frequencies use the Weil bound for Kloosterman sums
\cite[Lemma 10.4]{May}, in the form
$\tau(\ell)\sqrt\ell\,(j,A,\ell)^{1/2}$ at frequency $j$.
The sum of $(j,\ell)^{1/2}$ for $1\le j\le V_0$ is at most
$V_0\tau(\ell)$ by summing over divisors. This and the decay
of $\widehat W(jM/\ell)$ give the asserted bound.

For $c\mid\ell$, the condition $c\mid A$ forces $h$ to be
a multiple of $b_0=(c,u)$ since $(a_{d,r}v,u)=1$.
Also $(a_{d,s}u,\ell)=u$ since $\ell/u=ds$. Thus $k$
belongs to a single class modulo $c/b_0$ for fixed admissible
$h$. Excluding $h=0$ gives the bound
$O((H/b_0)(1+Hb_0/c))$ for the number of frequency pairs.
Since $c/b_0\mid\ell/u$, we obtain
\[
 \sum_{0<|h|,|k|\le H}\frac{(A,\ell)}{\ell}
       \ll\tau(\ell)\left(\frac{H}{u}+\frac{H^2}{\ell}\right)
       \ll x^{\zeta+o(1)}\frac{H g_0}{R}.
\]
This includes $r=s$. Use
$\sum_{r,s\sim R}(r,s)\ll R^2\log(2R)$ and
$\sqrt\ell\ll Z/\sqrt{D_0}$ to get
\[
     T_d\ll x^{\zeta+o(1)} M R^2
                 \left(\frac HR+\frac{H^2 Z}{M\sqrt{D_0}}\right).
\]
Substitution in \eqref{eq:cauchy} gives \eqref{eq:one} on
taking $\zeta$ small in terms of $\eps$.
\end{proof}

\subsect{Using the same divisor twice}
Continue to use scales of product $x$ as in
Section~\ref{sec:products}. All assertions below about
thresholds allow a small fixed error in the exponents, depending
on the margins in \eqref{eq:v}--\eqref{eq:r}.

If a smooth factor has exponent $\nu\ge h$ and $\nu\le\theta$,
use $R_*$ for $r\sim R$ in Lemma~\ref{lem:one} and the complementary
factor for $d\sim D_0$. Write $\lambda=\log_x Z=1/2+\delta+o(1)$.
The exponent of $D_0$ is $d_0=\lambda-r+o(1)$ with $r$ as in
\eqref{eq:r}. Both terms inside the parentheses in
\eqref{eq:one} save a power since
\[
                 1+6\delta-2\nu<d_0<\nu
\]
with fixed gaps. At $\nu=h$ the two required inequalities on
$r$ are $r<3/2-3\theta-5\delta$ and $r>b+\delta$.
For a free variable of exponent above $1-\theta$ one can count
directly with an interval cutoff. For each fixed cofactor the
discrepancy is $O(\tau(l))$ by inclusion-exclusion. The
cofactor has size at most $x^{\theta+\eta}$ for a sufficiently
small fixed $\eta>0$ absorbing the threshold error, so even
summing over all $l\le Y$ saves a power. The intervening range is
covered by Lemma~\ref{lem:ii} for the coefficients used below.

If three factors are smooth and the remaining sequence is
divisor bounded of scale $M\le x^b$, apply
\cite[Proposition 5.4]{May} with $R_*$ as the second factor
of the modulus. The required inequalities with power margins are
\[
           b< r-4\delta,\qquad
           b< (1/2+\delta-r)/2-2\delta.
\]
Both follow from \eqref{eq:r}. A remaining variable equal to one
can use scale $3/4$. We obtain the bound $O_{A,C}(x\LL^{-A})$
for the sum of maximal discrepancies, for any $A$, in all these
applications. The smooth weights may vary with the box,
with their derivative bounds uniform as above.

\section{Separating the factors without twisting the coefficients}\label{sec:cut}

The variables will be primes, free integers in intervals and
products of small primes. We must separate inequalities between
variables in a way which preserves \eqref{eq:sw}. We give the
details because a Fourier expansion of a comparison can
introduce weights on which that condition has yet to be proved.

\begin{lem}\label{lem:moment}
For fixed $D\ge0$, uniformly for $l\le X^{0.51}$ and $(a,l)=1$,
\[
            \sum_{\substack{n\le X\\n\equiv a\bmod l}}
                    \tau(n)^D\ll_D (X/l)\LL^{O_D(1)}.
\]
\end{lem}
\begin{proof}
There are at most two prime factors of $n$ exceeding $X^{2/5}$,
counted with multiplicity. Arrange the other primes in order,
starting a new block whenever the next product would exceed
$X^{2/5}$. Two successive blocks have product exceeding
$X^{2/5}$, so there are at most five blocks. Submultiplicativity
and the largest of the five divisor counts give
\[
           \tau(n)^D\ll_D
           \sum_{\substack{d\mid n\\d\le X^{2/5}}}\tau(d)^{5D}.
\]
The term $d=1$ also handles the empty list. In the progression
only $(d,l)=1$ occurs and there are at most $X/(dl)+1\ll X/(dl)$
possibilities for the cofactor. The harmonic sum of the divisor
weights is bounded by a fixed power of $\LL$ by the Euler product.
\end{proof}

\subsect{Dropping boundary sets}
For a set of integers $n\le X$ with
\begin{equation}\label{eq:bad}
      \#\{n\text{ in the set}:n\equiv a\bmod l\}
               \ll (X/l)\LL^{-D_0}+X^{0.45}
\end{equation}
in every reduced class for $l\in\F_\theta$, Cauchy--Schwarz
and Lemma~\ref{lem:moment} allow us to ignore errors on this
set bounded by any fixed power of $\tau(n)$, if $D_0$ is
sufficiently large. The same bounds apply to averages over
the reduced classes. Here $\sum_{l\in\F_\theta}1/l\ll\log\LL$
and $Y X^{0.45}$ saves a power.

In proving \eqref{eq:dist} for a bounded final weight use a
grid of spacing $X\LL^{-A-4}$ for the two endpoints, including
the ends of $\J_C$. Rounding costs $O(X\LL^{-A})$ after summing
over moduli. Work with a fixed pair of grid points, requesting
enough extra saving to sum over all pairs. Thereafter take
$\omega=\LL^{-D_2}$ with $D_2$ as large as needed. The
following boundaries satisfy \eqref{eq:bad} with $D_0$ arbitrarily
large by increasing $D_2$.
\begin{enumerate}
\item An interval of length $O(\omega X)$ at an endpoint is
handled by counting integers in a class.
\item If $n$ has a divisor in a window of ratio $1+O(\omega)$
around $X^g$ or $X^\theta$, sum $X/(dl)+1$ over the divisors
in the window. Their harmonic sum is $O(\omega+X^{-g})$
and their number is $O(X^{3/7})$.
\item For $n$ divisible by $pp'$ where
$\LL^{D_2}\le p\le p'\le X^g$ and $p'\le(1+O(\omega))p$,
sum over all integers in place of $p,p'$. The sum of
$1/(pp')$ is $O(\omega\LL+\LL^{-D_2})$ and the number
of pairs is $O(X^{2g})$. This includes $p=p'$.
\item If $n$ has at least five prime factors $>X^g$ with a
repetition among them, the repeated prime is at most
$X^{(1-3g)/2}\le X^{2/7}$. Sum $X/(p^2l)+1$ for
$X^g<p\le X^{2/7}$. The same argument applies for any
repetition with $X^g<p\le X^{1/4}$, even without five factors.
\end{enumerate}

\subsect{Small primes in blocks}
Put $P=X^g$. A variable supported on integers all of whose prime
factors are at most $P$ will have weight $1$ or $\mu$.
Use the greedy blocks of Lemma~\ref{lem:moment} with threshold
$P$, sorting the primes in increasing order with multiplicities.
A list of blocks $1<b_i\le P$ is the unique such list for its
product precisely when consecutive blocks satisfy
\begin{equation}\label{eq:blocks}
 P^+(b_i)\le P^-(b_{i+1}),\qquad b_i P^-(b_{i+1})>P.
\end{equation}
For a M\"obius weight require strict inequality in the first
comparison and take the product of $\mu(b_i)$. This gives the
correct weight also at nonsquarefree integers. The list at $1$
is empty. An initial lower bound $>P$ on the whole product is
equivalent to having at least two blocks. Their number is bounded
since consecutive blocks have product $>P$ and $g\ge1/7$.

Subdivide the sizes of the individual blocks, primes and free
integers into disjoint intervals of ratio at most $1+\omega$.
For blocks also subdivide their smallest and largest prime
factors, using singletons up to $\LL^{D_2}$ and intervals of
the same ratio thereafter. There are $\LL^{O(1)}$ boxes.
Any undecided comparison in \eqref{eq:blocks} is covered by
item 2 or 3 above. The same holds by items 1 and 2 for a
condition on the total product or on whether a pair product
exceeds $X^\theta$. Discard the undecided boxes together.
The number of representations of $n$ in all boxes is bounded
by a fixed power of $\tau(n)$ independently of $D_2$, by
disjointness and the bounded number of variables. This is
why improving the boundary estimates by increasing $D_2$
does not lose the saving again. A fixed Lipschitz function
of the exponents of products of the variables can be frozen
on each box at total pointwise cost $O(\omega\tau(n)^{O(1)})$.

After grouping variables, coefficients are divisor bounded
and supported in a dyadic interval of scale the product
of their scales, up to harmless endpoint choices.
For a free variable needed as a smooth factor with exponent
between $g-o(1)$ and $\theta+o(1)$ smooth its interval inside
the endpoints with relative transition width $\LL^{-D_3}$,
taking $D_3$ sufficiently large after $D_2$. A Gevrey cutoff
of order two, as in \cite[\S7]{Bal}, gives the derivative
bounds of Section~\ref{sec:smooth}. For example integrate a
normalised multiple of $\exp(-1/(t(1-t)))$ on $0<t<1$
extended by zero. The derivative bounds follow by Cauchy's
formula on circles of radius a small multiple of
$\min(t,1-t)$, where the modulus is $O(e^{-c/\min(t,1-t)})$
for an absolute $c>0$. Use the resulting step at both ends.
A very short interval may instead be discarded.
The error per box is covered by the proof of item 2 with
a divisor of the indicated size and width $\LL^{-D_3}$.
This time we allow for the number of boxes. Once $D_3$ has
been fixed the product estimates still allow arbitrary
logarithmic savings.

\subsect{Siegel--Walfisz after grouping}
A block of scale $T\ge X^\gamma$ for fixed $\gamma>0$
has weight $1$ or $\mu$, restricted by intervals for its
size and its extreme prime factors. We show \eqref{eq:sw}
even after imposing a subinterval. Put $Z=\exp(\sqrt{\LL})$.
Integers of size $O(T)$ all of whose primes are at most
$Z$ contribute $\ll T\LL^{-E}$ for every fixed $E$,
by Rankin's bound with exponent $1-1/\log Z$. Indeed the
Euler product is $\LL^{O(1)}$ since $p^{1/\log Z}\le e$
for $p\le Z$, while $T^{-1/\log Z}\le e^{-\gamma\sqrt{\LL}}$.

Write the remaining integer as $pu$ with $p=P^+(pu)>Z$.
For fixed $u$ the conditions on $p$ are interval conditions,
including when $u=1$. For the M\"obius weight use $p>P^+(u)$
and weight $-\mu(u)$, otherwise $p\ge P^+(u)$.
For $v\le\LL^H$ and $(u,vd)=1$ we have $v\le(\log p)^{2H}$.
Siegel--Walfisz for primes
\cite[Chapter 5]{IK} bounds the discrepancy in $p$ by
\[
             \ll_{E,H} (T/u)\LL^{-E}+O(\tau(d)).
\]
Here $\log p\ge\sqrt{\LL}$ and the last term removes primes
dividing $d$. For $(u,vd)>1$ both sums vanish. Summation over
$u\ll T/Z$ gives the claim with $E$ increased.
Single prime variables obey the same condition directly, and
free integers by elementary counting with inclusion-exclusion.
For $v>\LL^H$ take $H$ large in terms of the saving and use
the bound $O(T/v+1)$ for the class count and $1/\varphi(v)\ll v^{-1/2}$
for the factor in the average.

In each group of scale at least $x^{\theta-\xi}$ one variable
has scale $\ge X^\gamma$ for some fixed $\gamma>0$.
Freeze all other variables, adjusting the class by their inverses
when they are units and omitting them otherwise. The preceding
estimates prove \eqref{eq:sw} for the whole group since the
sum of the absolute coefficients on the other variables is
bounded by the product of their scales times $\LL^{O(1)}$.
In particular, splitting a group at a dyadic endpoint is allowed.

\section{Why five primes remain}\label{sec:five}

Here is the size argument behind the minorant. It is important
that the variables available for the smooth estimates are
individual free variables.

\begin{lem}\label{lem:sizes}
Suppose positive parts of sum one consist of small parts at most
$g$ and at most four further parts $z_i>g$. At least one of the
following alternatives holds.
\begin{enumerate}
\item Some subsum belongs to $[\theta,1-\theta]$.
\item Some $z_i$ is at least $h$.
\item There are three $z_i$ and the small parts sum to less
than $b$.
\end{enumerate}
\end{lem}
\begin{proof}
Suppose the first two alternatives fail. Each part is below
$\theta$, since $h<1-\theta$ and a small part is at most $g$.
Write $m$ for the sum of the small parts. Starting with any sum
of $z_i$ below $\theta$, one may add all the small parts without
reaching $\theta$. Indeed a first step reaching it could not
go past $1-\theta$, since $g=1-2\theta$. In particular
$m<\theta$ and $z_i+m<\theta$, so at least three $z_i$
are needed. If there are three, addition gives $1+2m<3\theta$.

With four, in each partition into two pairs precisely one pair
has sum greater than $1-\theta$. The two cannot both be that
large, and a pair below $\theta$ remains below it after adding
$m$. The three large pairs intersect one another. If they form
a triangle, its vertices sum to more than $3(1-\theta)/2$,
leaving less than $b\le g$ for the fourth part. Otherwise
the three large pairs have a common vertex. The opposite three
pairs have sums less than $\theta-m$. Thus the common vertex
has size greater than $1-m-3(\theta-m)/2=h+m/2$, a contradiction.
\end{proof}

\subsect{A logarithm with only six terms}
Let $\mathbf e$ be the identity for Dirichlet convolution and
$\mathbf 1$ the constant function one. With $P=X^g$ put
\[
  U=\ind_{P^+(\cdot)\le P},\qquad M=\mu U,\qquad
  R=\ind_{P^-(\cdot)>P}-\mathbf e .
\]
Then $M*U=\mathbf e$ and
\begin{equation}\label{eq:rough}
 R=M*(\mathbf1-U)
   =M*(\ind_{n>P}-U\ind_{n>P}).
\end{equation}
The cut at $P$ is exact because $\mathbf1-U$ vanishes below
and at $P$. The Euler product for $\mathbf e+R$ gives, on
integers $n\le X$,
\begin{equation}\label{eq:log}
      \sum_{j=1}^6\frac{(-1)^{j-1}}j R^{*j}(n)
          =\sum_{p>P}\sum_{\nu\ge1}\frac{\ind_{n=p^\nu}}{\nu}.
\end{equation}
This is the formal logarithm for convolution. The truncation
holds since $P^7\ge X$ and a nonzero factor of $R$ has index
strictly larger than $P$.

On $\J_C$ the right side is the prime indicator up to higher
powers, which are negligible for \eqref{eq:dist}.
For squares the congruence $z^2\equiv a\bmod l$ has at most
$4\cdot2^{\omega(l)}=X^{o(1)}$ solutions modulo $l$, by the
unit groups at prime powers, where $\omega(l)$ counts distinct
prime divisors. This costs $X^{o(1)}(1+\sqrt X/l)$ per
modulus, including the average. Cubes and higher powers cost
$O(X^{1/3}\LL)$ even before imposing a class.

\subsect{At most four free variables}
For $j\le4$ expand each copy of $R$ by \eqref{eq:rough}.
After the block decomposition of Section~\ref{sec:cut} the
factors consist of small blocks of size $\le P$ and at most
four free variables $>P$. Take a tuple from a contributing
box and use logarithms of its factors to base $X$. Their sum
is $1+O_C(\log\LL/\LL)$. If there is a free variable add the
deficit to one of them. Otherwise distribute it among the small
parts without exceeding $g$. If there are $k$ small parts and
$kg<1$, the latter box cannot contribute for large $X$, since
$k$ is bounded independently of $X$. Thus the adjustment is
possible, and it changes exponents by $o(1)$.

Apply Lemma~\ref{lem:sizes}. In the first case group the
designated factors and use Lemma~\ref{lem:ii}, with the
Siegel--Walfisz verification of Section~\ref{sec:cut}.
In the absence of that case, a variable in the second case is
free and has exponent at most $\theta$ or at least $1-\theta$,
up to $o(1)$. The one-factor estimate or direct counting in
Section~\ref{sec:smooth} applies. In the last case the three
large variables are all free, and the remaining product has
exponent at most $b+o(1)$. Smooth the three free variables as
in Section~\ref{sec:cut} and use Maynard's three-factor estimate.
All applications have fixed margins. In each, after the removal
of comparisons, the factors carry separate weights.
This handles $j\le4$ in the sum of maximal discrepancies.

\subsect{Five or six prime factors}
For $j=5,6$ leave the rough numbers unexpanded.
With six prime factors, use two triples. This includes the case
$j=5$ with one composite variable, necessarily a product of two
primes. Open this variable into ordered prime pairs with factor
$1/2$ for distinct primes. Repetitions have negligible total
cost by item 4 of Section~\ref{sec:cut}, both when deleting
them and when restoring them to allow independent factors.
The exponent of each triple is at least $3g\ge\theta$.
Lemma~\ref{lem:ii} applies after subdivision.

There remain five prime factors in the term with coefficient
$1/5$. If some pair product is at least $X^\theta$ use that
pair and the complementary triple in Lemma~\ref{lem:ii}.
Choose a pair for each box after the comparisons have been
settled. In all these applications the number of boxes and
pairs of grid endpoints is a fixed power of $\LL$ and the
available logarithmic savings are arbitrary. We are left with
the five distinct primes defining $\RR$. Each product occurs
$5!$ times. Thus \eqref{eq:log} proves \eqref{eq:dist} for
\begin{equation}\label{eq:minus}
                        \ind_{\PP}-24\ind_{\RR}.
\end{equation}
The sign of this coefficient after moving the term to the
prime side is what yields a pointwise minorant.

\section{Regrouping a pair gives the opposite sign}\label{sec:pairs}

The discrepancy of $\ind_{\RR}$ enters \eqref{eq:minus} with a
minus sign. To produce the opposite sign we sum over a pair of
primes by first allowing their product to be a rough integer.
The other three primes remain visible. For
$n=p_1p_2p_3 m$ write
\[
  z_i=\log_X p_i,\quad u=\log_X m,\quad
  s=z_1+z_2+z_3+u=\log_X n.
\]
On the section $s=1$ the projection of the closed region for
five primes, replacing the last two exponents by their sum, is
\begin{equation}\label{eq:projection}
 \Proj=\{(\mathbf z,u): s=1,\quad u\le\theta,\quad
         z_i+z_j\le\theta\ (i\ne j),\quad z_i+u/2\le\theta\}.
\end{equation}
Indeed, if any split is possible then the split into two halves
works. Each of the resulting five coordinates is at least $g$
by taking two disjoint pairs among the other four. Each is
at most $(4\theta-1)/3<1/4$ by adding the four inequalities
through it. Also $u\ge h$ by adding the three inequalities
between the visible exponents.

Let $F=F_X$ be nonnegative and uniformly bounded, symmetric in its
first three coordinates, with Lipschitz constant $O(\sqrt{\LL})$
and support in a sufficiently small fixed neighbourhood of $\Proj$
in $\R^4$. On the intervals under consideration it is enough
that these conditions hold on the relevant slab
$1-O_C(\log\LL/\LL)\le s\le1$. In a box of relative width
$O(\omega)$ the error in freezing $F$ is $O(\omega/\sqrt{\LL})$
per tuple since each exponent changes by $O(\omega/\LL)$.
Define
\begin{equation}\label{eq:BF}
  B_F(n)=\sum_{\substack{p_1<p_2<p_3,\ p_1>P\\
                       n=p_1p_2p_3m,\ P^-(m)>P}} F(\mathbf z,u).
\end{equation}
Use $T_F$ for the part with $m$ prime. The support neighbourhood
will depend only on the fixed parameters of the product estimates.
On $n\le X$ the sum is uniformly bounded because at most six
prime factors of $n$ exceed $P$, counted with multiplicity.

\begin{lem}\label{lem:B}
The weight $B_F$ satisfies \eqref{eq:dist}. So does the sum
$T_F+B_F\ind_{\RR}$. We make no such assertion for the two
summands separately.
\end{lem}
\begin{proof}
For $B_F$ first use ordered triples with a factor $1/6$ in
place of increasing triples. The repetitions are negligible by
item 4 of Section~\ref{sec:cut} since the $z_i$ are strictly
below $1/4$ on the support. Write $m=db'$ by expanding
\[
                  \ind_{P^-(m)>P}=\sum_{d\mid m}\mu(d)U(d).
\]
Use the blocks of $d$ and the boxes of Section~\ref{sec:cut},
freezing $F$ in each box. The remaining variable $b'$ is free.

For the choice of groups only, number the visible exponents
in increasing order in a representative tuple. Up to an error
as small as desired with the width of the neighbourhood,
\[
                 z_2+z_3\le\theta,\qquad z_1\le\theta/2 .
\]
Start with the product of the second and third primes and
adjoin blocks of $d$ until the exponent first reaches $\theta$.
At a crossing the exponent is at most $\theta+g=1-\theta$,
and Lemma~\ref{lem:ii} applies. If the starting pair was already
at or just above the threshold, use it directly. With no
crossing we have
\[
           \log_X b'>s-z_1-\theta
                        \ge h-O(\operatorname{dist}((\mathbf z,u),\Proj))
                                 -o(1).
\]
Apply Section~\ref{sec:smooth} or Lemma~\ref{lem:ii} to this
variable according to its size. The fixed margins allow us
to choose the support neighbourhood before taking $X$ large.
This proves the assertion for $B_F$.

On the support $m>1$. If it is composite then $n$ has five
or six prime factors above $P$. For six primes or for five primes
with some pair product $\ge X^\theta$, open $m$ into ordered
prime lists with the reciprocal factorial as coefficient.
The last argument of Section~\ref{sec:five} applies unchanged,
including the removal of repetitions. The weight $F$ can again
be frozen in each box. This proves the second assertion.
\end{proof}

\subsect{How to assign the ten weights}
For a pair of hidden primes in an element of $\RR\cap\J_C$
put
\begin{equation}\label{eq:coordinates}
    c_0=(5\theta-2s)/2,\qquad k=\frac{\theta-u}{c_0},\qquad
    x_i=\frac{\theta-z_j-z_h}{c_0}\quad
                    (\{i,j,h\}=\{1,2,3\}).
\end{equation}
Here $c_0$ is bounded away from zero since $\theta>2/5$ is
fixed. The three $x_i$ are the labels, in the same units as
$k$, of the three pairs disjoint from the hidden pair.
In these coordinates
\begin{equation}\label{eq:poly}
       k,x_i\ge0,\qquad 2k+\sum_{i=1}^3x_i=2,\qquad
                          k+2x_i\le2 .
\end{equation}
The last inequalities express $u+2z_i\le2\theta$, and all
labels are in $[0,1]$. Using the actual $s$ in
\eqref{eq:coordinates} makes the equality in \eqref{eq:poly}
exact throughout the interval.

Let $G$ be a Lipschitz function on $[0,1]^2$ satisfying
\begin{equation}\label{eq:G}
 G(k,x)=-G(x,k),\qquad
        H(k,\mathbf x)=1+\sum_{i=1}^3G(k,x_i)\ge0
                       \quad\text{on \eqref{eq:poly}}.
\end{equation}
Assign the weight $H$ to the hidden pair. For instance, the
entry $G(k_{12},k_{34})$ for hidden pair $12$ has a matching
entry $G(k_{34},k_{12})$ for hidden pair $34$, where $k_{ij}$
denotes the label of pair $ij$. All increments cancel in this
way. Summing $H$ over the ten choices gives exactly ten.

For comparison, one of the constant-sum identities in
\cite[(3.1)]{Vahedi} is
\[
  \sum_{1\le i<j\le5}(y_i^2+8y_iy_j+y_j^2)
                              =4\Big(\sum_i y_i\Big)^2 .
\]
An individual summand here depends on $y_i y_j$ as well as
$y_i+y_j$. In \eqref{eq:BF} the split of $u$ is unavailable.
The use of disjoint pairs in \eqref{eq:G} makes every weight
computable from $u$ and the three visible exponents.

To define $F$ on the range $s\le1$, clip the arguments
of $G$ to $[0,1]$ individually and take the positive part of
the resulting $H$. Multiply by
\begin{equation}\label{eq:taper}
  \max(0,1-\sqrt{\LL}\,D),\qquad
  D=\max\{0,u-\theta,\ \max_{i\ne j}(z_i+z_j-\theta),\
                         \max_i(z_i+u/2-\theta)\}.
\end{equation}
This has the required Lipschitz bound since $c_0$ is bounded
below on $s\le1$. On every $\J_C$ with $C$ fixed, its support
in the possible exponents lies in any fixed neighbourhood of
$\Proj$ for large $X$, by compactness. For projections of
elements of $\RR\cap\J_C$ there is no clipping and the factor
in \eqref{eq:taper} is exactly one.

Consequently $T_F+10\ind_{\RR}$ satisfies \eqref{eq:dist}.
Adding $12/5$ times this weight to \eqref{eq:minus} gives
\begin{equation}\label{eq:plus}
                    \rho^+=\ind_{\PP}+\frac{12}{5}T_F .
\end{equation}
This is pointwise a majorant. No assumption on the signs of the
discrepancies in the individual classes has been made.

\section{The mass on intervals and the lower bound}\label{sec:mass}

For the minorant let $\D_\theta$ be the set
\[
  \sum_{i=1}^5y_i=1,\quad y_i>g,\quad
                       y_i+y_j<\theta\quad(i\ne j).
\]
In integrals on this set eliminate $y_5$. In integrals on $\Proj$
eliminate $u$. Put
\begin{align}
 C^-(\theta)&=\frac15\int_{\D_\theta}
                       \frac{\dd y_1\cdots\dd y_4}{y_1\cdots y_5},
                                                   \label{eq:costminus}\\
 C^+(\theta;G)&=\frac25\int_{\Proj}
       H(k,\mathbf x)\frac{\dd z_1\dd z_2\dd z_3}{z_1z_2z_3u}.
                                                   \label{eq:costplus}
\end{align}
Use $s=1$ in \eqref{eq:coordinates} in the second integral.

\begin{lem}\label{lem:mass}
In the notation of Theorem~\ref{th:weights}, the normalised mass
of the minorant is $1-C^-(\theta)+o(1)$ and that of the
majorant is $1+C^+(\theta;G)+o(1)$. Both assertions are uniform
in the indicated intervals and moduli.
\end{lem}
\begin{proof}
Write $I=(a,b']\subset\J_C$. For the term with five primes count
ordered lists and divide by $5!$. Repetitions cost $O(X/P)$
up to a fixed factor on summing over multiples of $p^2$, $p>P$.
For the term with four primes in \eqref{eq:plus} the three
visible primes give the divisor $3!$ by symmetry. Thus the
two constants are $24/5!=1/5$ and $(12/5)/3!=2/5$.
All the prime factors on either support in $\J_C$ exceed $P$
for large $X$, since the last prime in \eqref{eq:plus} has
exponent at least $h-o(1)>g$ in the four-prime contribution.
The $O(1)$ primes dividing $l$ and exceeding
$P$ together cost $O(X/P)$ in either sum.

Fix all but the last prime, and write $r$ for their product.
For the term with four primes take the last prime to be $m$.
Whenever the last prime can contribute,
$\log_X r\le1-g$ and
\[
   \frac{X}{r\LL^C}\le\frac ar<\frac{b'}r\le\frac Xr,\qquad
                  \frac{|I|}r\ge\frac{X}{2r\LL^B}.
\]
The prime number theorem with arbitrary logarithmic savings
\cite[Chapter 5]{IK} at the two endpoints gives, uniformly,
\[
    \#(\PP\cap(I/r))=(1+o(1))
                  \frac{|I|}{r\LL(1-\log_X r)}.
\]
In evaluating restrictions and weights the last exponent
differs from $1-\log_X r$ by $O_C(\log\LL/\LL)$. Thus one
may use its limiting value away from fixed small neighbourhoods
of the boundary hyperplanes. The same count without restrictions
bounds the contributions in those neighbourhoods. On compact
subintervals of $(0,\infty)$ the prime measures
$\sum_p p^{-1}\delta_{\log_X p}$ converge weakly to $\dd y/y$
by Mertens' theorem. In their product measures the limiting
mass of the boundary neighbourhoods tends to zero with their
width. This proves the integral formula for the minorant.
The prime term itself contributes $1+o(1)$ by the same prime
number theorem.

For the majorant, replacing the last exponent in $F$ costs
$O_C(\log\LL/\sqrt{\LL})$ in the normalised mass. On the
section $s=1$, the cutoff in \eqref{eq:taper} is one on $\Proj$
and vanishes outside any fixed neighbourhood for sufficiently
large $X$. To pass to the limit with the varying cutoff, bound
the difference by a constant times the measure of a fixed
neighbourhood of the boundary, and shrink the neighbourhood
after the limit superior. All denominators stay bounded away
from zero, and the extra cuts at $g$ on the projected region
affect at most a set of measure zero. This proves the lemma.
\end{proof}

\subsect{A simplex for the minorant}
The domain $\D_\theta$ increases with $\theta$, so it suffices to
bound its integral at $3/7$. Write $e=\theta-2/5$,
$y_i=1/5+e t_i$, and order the $t_i$ increasingly. Their sum
is zero. Setting $d_i=t_{i+1}-t_i$ for $1\le i\le4$, the condition
$t_4+t_5<1$ becomes
\[
               2d_1+4d_2+6d_3+3d_4<5,\qquad d_i\ge0 .
\]
This implies $t_1>-2$ by the two remaining disjoint pairs, so
the first coordinate exceeds $g$ automatically. The determinant
from the four gaps to $t_1,\ldots,t_4$ has absolute value $1/5$.
Permutations preserve the section measure since exchanging
the eliminated coordinate with another has Jacobian of absolute
value one. Thus the volume in $y_1,\ldots,y_4$ is
\[
  \frac{5!}{5}\frac{5^4 e^4}{4!\,2\cdot4\cdot6\cdot3}
                           =\frac{625e^4}{144}.
\]
For example, near the endpoint $2/5$ the vanishing of the linear
term of $1/\prod_i y_i$ by $\sum t_i=0$ gives
\[
           C^-(2/5+e)=\frac{390625}{144}e^4+O(e^6).
\]

To bound $C^-$ for all $\theta$, keep the factor $t^4=(35e)^4$
from the volume. At fixed gap coordinates $1/\prod_i y_i$
is convex in $t$ by log-convexity. Interpolate between $t=0$,
where all $y_i=1/5$, and $t=1$. The first value, multiplied by
$625/(5\cdot144\cdot35^4)$, is $C_0$. At $t=1$ the integrand
is also convex in the gaps. Its average over the ordered simplex
is at most the arithmetic mean of its values at the five
vertices, by integration of barycentric coordinates.
At the origin in
gap coordinates and then on each axis in order, the values
after multiplication by $625/(5\cdot144\cdot35^4)$ are
\[
       \frac{390625}{144\cdot35^4},\quad
       \frac{7}{3645},\quad\frac{56}{30375},\quad
       \frac{7}{3840},\quad\frac{189}{102400}.
\]
Their mean is $8280933433/4480842240000<1/541$,
proving \eqref{eq:minusmass}.

\section{A choice of pair weights costing less than one per cent}\label{sec:choice}

We now specify $G$. On the grid of step $1/6$ in each variable
use the following values of $10G(i/6,j/6)$ for $i>j$.
\begin{equation}\label{eq:nodes}
 \begin{array}{c|rrrrrr}
     i\backslash j&0&1&2&3&4&5\\\hline
     1&2\\
     2&4&2\\
     3&1&2&4\\
     4&1&4&7&14\\
     5&3&6&9&13&0\\
     6&5&6&0&0&0&0
 \end{array}
\end{equation}
Use zero on the diagonal and antisymmetry above it.
Interpolate affinely on the triangles obtained by drawing the
diagonal of slope $-1$ in each square. This preserves antisymmetry.
To see a nonconstant assignment at $s=1$, write the five exponents
as $\theta/2-c_0 v_i$ and take
$\mathbf v=(1/6,1/6,1/6,1/6,1/3)$. A pair has label $v_i+v_j$.
For the six pairs of label $1/3$ the three disjoint labels
are $1/3,1/2,1/2$, giving $H=1-2(4/10)=1/5$.
For the other four pairs each disjoint label is $1/3$, giving
$H=1+3(4/10)=11/5$. These weights sum to ten.
Small perturbations with fixed sum give distinct exponents
and preserve the strict pair inequalities.

The entries were chosen by a linear optimisation with positivity
constraints. The following two finite calculations use only the
table, with no numerical optimisation required to check the bound.

\subsect{Positivity}
Cut the polytope \eqref{eq:poly} by the planes on which
$6k$, $6x_i$ or $6(k+x_i)$ is integral. On each cell $H$
is affine. At any vertex all the coordinates are multiples
of $1/144$. To see this put $K=6k$, $X_i=6x_i$. Active
constraints for $X_i$ have the form $X_i=a_i+b_i K$ with
$a_i$ integral and $b_i\in\{0,-1,-1/2\}$. If $K$ is fixed
directly or by the intersection of two such bounds for the same
coordinate then $K$ is integral. At most one $X_i$ can still
be left to the sum condition. Otherwise all three coordinates
must be constrained and
\[
           (2+\textstyle\sum_i b_i)K=12-\textstyle\sum_i a_i
\]
must determine $K$. Its coefficient is a nonzero multiple of
$1/2$ between $-1$ and $2$. Thus the denominator
of $K$ divides $12$, and those of the $X_i$ divide $24$.
This proves the grid assertion.

On the grid in units of $1/144$ write $a(t,j)=240G(t/144,j/144)$,
an integer by \eqref{eq:nodes}. For $0\le t\le144$ take
$0\le i\le j\le l\le\lfloor(288-t)/2\rfloor$ with
$l=288-2t-i-j$. The calculation in Appendix~\ref{app:weight}
gives
\[
 \#\{(t,i,j,l)\}=172921,\qquad
       \min(240+a(t,i)+a(t,j)+a(t,l))=0 .
\]
This covers all vertices up to permutation, proving \eqref{eq:G}.

\subsect{A common majorant for the density}
On $s=1$, the inverse of \eqref{eq:coordinates} is
\begin{equation}\label{eq:inverse}
    z_i=1-2\theta+c_0(k+x_i),\qquad u=\theta-c_0 k,\qquad
    k=1-\tfrac12\sum_i x_i,\qquad c_0=5e/2 .
\end{equation}
Here $e=\theta-2/5$. The region in \eqref{eq:poly} is exactly
the image of $\Proj$, and the absolute Jacobian from
$(x_1,x_2,x_3)$ to $(z_1,z_2,z_3)$ is $c_0^3/2$.
The factor
$c_0^3=(t/14)^3$ accounts for the third power of $t$ in
\eqref{eq:plusmass}. For fixed $k,\mathbf x$, the four factors
in $z_1z_2z_3u$ are affine in $t$. We interpolate their
reciprocal product by convexity between $t=0$ and $t=1$.

At $t=1$ put $M=(14/3)^2\cdot7\cdot(7/3)$. We claim
\begin{equation}\label{eq:major}
                      \frac1{z_1z_2z_3u}\le M(1-k/5).
\end{equation}
The left side is convex. The vertices of \eqref{eq:poly},
up to permutation, are
\[
        (1;0,0,0),\qquad(2/3;2/3,0,0),\qquad(0;1,1,0),
\]
with $k$ first. For $0<k<1$ each $x_i$ must be at zero or
$1-k/2$, and the sum forces just one nonzero entry.
The two endpoints give the other vertices.
The left side of \eqref{eq:major} takes respective values
$(14/3)^3(14/5)$, $21^4/(5\cdot4\cdot4\cdot8)$ and $M$,
which satisfy the three linear bounds.
At $t=0$ the product of the inverses is $5^4/2$,
less than $(11/10)(4/5)M$. Thus the bound valid for the
whole range is $(1+(1-t)/10)M(1-k/5)$.

\subsect{A two-dimensional integral}
Set $x=x_1$ and replace $x_3$ by $k$, with a factor $2$ in
the measure. On the region
\[
    D=\{(k,x):k,x\ge0,\quad 2k+x\le2,\quad k+2x\le2\}
\]
the length in $x_2$ is $\min(2-2k-x,k+x)$, since $x_2,x_3$
are in $[0,1-k/2]$ and sum to $2-2k-x$.
Apply this interpolated bound to the whole nonnegative $H$ before
using symmetry in its three summands. We obtain
\begin{equation}\label{eq:two}
 \frac{C^+(\theta;G)}{t^3(1+(1-t)/10)}\le
   \frac7{135}\int_D\min(2-2k-x,k+x)
                     (1-k/5)(1+3G(k,x))\dd k\dd x.
\end{equation}
The separate factor $1+3G$ need not be nonnegative. For $G=0$
the right side is $98/6075$, above the desired $1/100$.

Intersect each triangle of the interpolation with $D$ and split
at $3k+2x=2$. On each resulting polygon integrate the product
of three affine functions by triangulation. For barycentric
coordinates $\lambda_i$ on a triangle, the integral of
$\lambda_i\lambda_j\lambda_l$ divided by the area is $6/60$,
$2/60$ or $1/60$ as the indices have one, two or three distinct
values. This follows by integration on the unit simplex.
The rational calculation in Appendix~\ref{app:weight} gives
for the right side of \eqref{eq:two}
\[
                         \frac{10412017}{1049760000}<\frac1{100}.
\]
This proves \eqref{eq:plusmass} and completes
Theorem~\ref{th:weights}.

\section{Finding the three divisors}\label{sec:div}

From now on $\delta=10^{-5}$ and $Y=X^{0.50001}$. We give
an explicit family for Theorem~\ref{th:main}. To keep the
margins visible write
\[
                        [d]=10^6\log_X d .
\]
In these units $\lambda=[l]=500010+o(1)$ uniformly for
$Y/\LL<l\le Y$. For the two rows in \eqref{eq:rows}, respectively,
use the parameters
\begin{equation}\label{eq:WG}
    (W_0,G)=(71520,357100)\quad\text{or}\quad (77500,366100).
\end{equation}
Define $\A$ within this range of moduli by the conditions
\begin{equation}\label{eq:A}
   V\mid l,\quad 950\le[V]\le37800,\qquad
   W\mid l,\quad W_0\le[W]\le99969,\qquad [P^+(l)]\le G .
\end{equation}
The short divisor $V$ meets \eqref{eq:v} since the four open
intervals there overlap and together contain this whole range.
For example the lower end of the last column in the new units
is $10(1+1/0.011)<920$, and the upper end of the first column
is $500000/13.2>37800$.

\begin{lem}\label{lem:A}
The family $\A$ is covered, for large $X$, by a fixed finite
union of families $\F_\theta$ with a common positive margin.
For the second row we may take $\theta\le0.422531$.
\end{lem}
\begin{proof}
Put $S=[W]$, $s=\lfloor S\rfloor$ and take
\[
                        \theta=(500031-s)10^{-6}.
\]
This is at most $0.422531$ for the second row. In both
cases $2/5<\theta<3/7$ and \eqref{eq:w} holds with gaps at
least one in the new units. In these units the two endpoints
in \eqref{eq:r} are
\[
                 L_0=250086.5-1.5s,\qquad U_0=3s-143 .
\]
For any divisor of $l/W$ of size $z$ in the new units,
the four sizes $z,z+S,\lambda-z,\lambda-z-S$ are available
among the divisors of $l$. Thus it is enough to place $z$
in the union of
\begin{align*}
   &(L_0-S,U_0-S),\qquad (L_0,U_0),\\
   &(\lambda-U_0-S,\lambda-L_0-S),\qquad
                                      (\lambda-U_0,\lambda-L_0).
\end{align*}
The first two overlap, as do the last two, since
$U_0-L_0-S\ge89.5$. The middle two intersect by
$2U_0+S-\lambda\ge344-o(1)$ and $2L_0+S<\lambda-1000$.
Moreover $2S-L_0>200$ and
$\lambda-L_0\ge249922+1.5S-o(1)$. Hence the union covers
$[S,249912+1.5S]$ with fixed margins, even if all four
intervals are shortened by one unit at each end.

If a prime factor of $l/W$ has size at least $S$, it is
suitable since $G\le249912+1.5W_0\le249912+1.5S$. Otherwise multiply
prime factors of $l/W$ with multiplicities until the size first
reaches $S$. This is possible since $\lambda>2S$, and the
resulting size is less than $2S$. This supplies $R_*$ and
proves the lemma, since $s$ takes only finitely many values.
\end{proof}

\subsect{The additional family with an asymptotic formula}
Let $\B$ denote the family of \cite[Theorem 1.3]{Div} in
$Y/\LL<l\le Y$, at $\delta=10^{-5}$ with margin $10^{-8}$.
Besides the test \eqref{eq:v} with this margin, its conditions,
in units of $10^{-6}$, ask for
\[
  R\mid l,\quad G_*\mid l/R,\quad E_1,E_2,E_3\mid R,
                                     \qquad W\mid l
\]
with $\rho=[R]$, $\gamma_*=[G_*]$, $e_i=[E_i]$, $w=[W]$
satisfying
\begin{align}
  100040<\rho&\le140000,\nonumber\\
  \gamma_*+e_1+e_2+e_3+60&<w<99970,\label{eq:B}\\
             5(\rho-99970)&<\gamma_*+2e_1+e_2+e_3 .\nonumber
\end{align}
The strict inequalities have a margin of at least $0.01$
in these units. The $E_i$ may coincide, and any of them or
$G_*$ may be one. On $\B$ the cited result gives arbitrary
logarithmic savings for the prime indicator in the sum of
discrepancies with maxima over the class and upper endpoint.
Taking differences handles both endpoints. The prime number
theorem and the proof of Corollary~\ref{cor:good} show that all
but $O_{A,B}(Y\LL^{-A})$ members are good for both rows.

Our family $\U$ for each row of Theorem~\ref{th:main} is
$\A\cup\B$ with the corresponding parameters.
By Lemma~\ref{lem:A} and Corollary~\ref{cor:good} it remains
to prove the lower density bound for this union. In particular,
on the part covered by $\B$ we use the earlier asymptotic formula
directly, without imposing the bound on $P^+(l)$ in \eqref{eq:A}.

\section{Counting the union without multiplicity}\label{sec:count}

Fix $0\le c<1$. We count in $(cY,Y]$, omitting $l\le Y/\LL$
at a final cost $o(Y)$. We adapt the first-success count of
\cite{Div}. The key change is to separate two possibilities
for the large prime factors of the cofactor.

\subsect{Tests on a list of primes}
Use $K=500010$, $T=950$ and the parameters
\[
  \begin{array}{c|rrrrr}
       &W_0&G &d&B_0& \text{number of bins}\\\hline
    1&71520&357100&500&118950&236\\
    2&77500&366100&350&118900&337
  \end{array}
\]
in the units $[p]$. Use the intervals $[t_i,t_i+d)$ with
$t_i=T+id$ and $0\le i<(B_0-T)/d$.
We call these intervals bins. Read the nonempty
bins of the factors of $l$ in decreasing order, treating all
primes of a bin together. For a lower bound keep only lists with
at most five primes, each of multiplicity one in $l$. If a subset
$S$ of the positions read so far has sums $a(S),b(S)$ of the
lower and upper bin endpoints, respectively, put
\[
                w_*=\max_{b(S)<99970} a(S).
\]
The empty set is allowed. Stop only in a bin with upper endpoint
at most $37800$, so that any prime in this bin serves as $V$.
Use two disjoint cases.
\begin{enumerate}
\item[0.] No prime factor has size $\ge G$.
Accept if $w_*\ge W_0$, by \eqref{eq:A}, or by either test
below.
\item[1.] There is a prime factor of size $>G$, with no factor
of size in $[B_0,G]$. Use only the tests below.
\end{enumerate}
For the common tests take a subset $R'$ with $a(R')>100040$
and $b(R')\le140000$.
\begin{enumerate}
\item If $R'=F'\sqcup E'$ with both parts nonempty, accept
when some $j=0,1,2$ gives
\[
         w_*>(j+1)b(E')+60,\qquad
                  5(99970-b(F'))>(3-j)b(E').
\]
\item Accept if some subset $H'$ disjoint from $R'$ has
\[
             5(b(R')-99970)<a(H'),\qquad w_*>b(H')+60 .
\]
\end{enumerate}
In both tests let $R$ be the product on $R'$ and take $W$
from a set attaining $w_*$. In the first use the product on
$E'$ as $E_1$ and as $j$ more of the $E_i$, with all other
divisors on the right of \eqref{eq:B} equal to one. Indeed
$5(99970-[F])>(3-j)[E]$ for the products $F,E$ on $F',E'$
is precisely the last comparison of \eqref{eq:B}. In the
second take $G_*$ from $H'$ with all $E_i=1$.
The integer endpoints guarantee the required strict margins.
Thus every acceptance puts $l$ in $\A\cup\B$ in the
range $Y/\LL<l\le Y$.

For example, take the second row, case 0, with two bins
starting at $80050$ and $9000$ holding one prime each and
no others read. These starts are $950+226\cdot350$ and
$950+23\cdot350$. The smaller prime supplies $V$ and the
larger supplies $W$. Their combined exponent is below $100040$,
so the two tests from \eqref{eq:B} have no candidate $R'$ on
this list.

\subsect{Three counts for the cofactor}
Let $t$ be the lower endpoint of the last bin read. For
$U=X^{10^{-6}v}$ count integers in $(cU,U]$ with the
following allowed prime factors, measured in the same units.
\begin{itemize}
\item In the first count all prime factors have size $<t$.
\item In the second all have size $<t$ or in $[B_0,G)$.
\item In the third exactly one prime factor has size $>G$
and all others have size $<t$.
\end{itemize}
For $j\le v\le j+1$, $0\le j<K$, define $S_j,F_j,H_j$
for these counts in order. With $P_D(i)=\sum_{0\le m<i}D_m$
for any sequence $D$, set $S_j=F_j=1$ for $j<t$ and
$H_j=0$ for $j\le G$. Elsewhere take
\begin{align}
 S_j&=\frac{P_S(j)-P_S(j+1-t)}{j+1},\nonumber\\
 F_j&=\frac{P_F(j)-P_F(j+1-t)+P_F(j-B_0)-P_F(j+1-G)}{j+1},
                                                   \label{eq:rec}\\
 H_j&=\frac{P_H(j)-P_H(j+1-t)+P_S(j-G)}{j+1},\nonumber
\end{align}
rounding each quotient down to a multiple of $10^{-12}$.
The prefix sum is zero for a nonpositive argument.

\begin{lem}\label{lem:cofactor}
Each count divided by $(1-c)U$ is at least its indicated value
minus $o(1)$, uniformly for $v$ in compact subsets of $(0,K]$.
\end{lem}
\begin{proof}
Use induction on $j$. For $v\le t$ the first two counts are
unrestricted up to a possible endpoint. All the zero lower
bounds hold without estimation. For a count at a remaining
index, give each admissible integer $m$ the weight
$\sum_{p\mid m}[p]/(j+1)\le1$, using distinct primes.
Extract the prime $p$ and count the remaining integer in
$(cU/p,U/p]$ by the induction hypothesis.

For $i<v-[p]<i+1$ and $j+1-t\le i<j$, the extracted
prime has size $<t$ and one can continue with the same
count at $i$. For $j+1-G\le i<j-B_0$ it has size in
$[B_0,G)$, giving the extra terms for $F$. For $0\le i<j-G$
it has size $>G$ and we use the first count for the remaining
integer in the calculation of $H$. There is room for at most
one such prime since $K<2G$. In each count these alternatives
for a single prime are disjoint. The weight already accounts
for multiple choices of distinct primes in the same integer,
and extracting $p$ once also works when $p^2\mid m$.

First restrict $v-[p]\ge\epsilon$ for fixed $0<\epsilon<1$.
The induction estimates then apply uniformly. For each complete
interval in these units the sum of $[p]/p$ is $1+o(1)$,
uniformly, by Mertens' estimate for $\sum_{p\le x}(\log p)/p$.
The cutoff can shorten only the interval $i=0$ and its cost
in the lower bound is $O(\epsilon)$. Take lower limits and
then let $\epsilon$ decrease to zero. This proves \eqref{eq:rec}
as a lower bound, also after the rounding.
\end{proof}

\subsect{Combining the lists}
In each case stop at the first successful bin. For a list ending
in bin $i$ require the cofactor to have no primes in $[t_i,B_0)$,
using $F$ for case 0 and $H$ for case 1. This specifies exactly
the primes read, including the whole last bin. In a recursion
which adds one prime at a time one may still extend an accepted
list within its last bin, since that gives a different multiplicity
in that bin. Success persists on extension because the same
subsets are still available. One must never extend such a list
to a smaller bin. This proves disjointness between retained lists,
and the two cases are disjoint by the condition at $G$.

For a nonincreasing list of indices $i_1,\ldots,i_k$, $i_k=i$,
put
\[
   U_0=K-\sum_{\nu=1}^k t_{i_\nu},\quad
   L_0=U_0-kd,\qquad s_0=500000 .
\]
Keep only $L_0>0$ in case 0 and $L_0>G$ in case 1.
For the corresponding sequence $D=F,H$ at $t=t_i$, take
\[
    C_0=\left\lfloor s_0\min_{L_0\le j<U_0}D_j\right\rfloor,
    \qquad M_i=\left\lfloor\frac{2ds_0}{2t_i+d}\right\rfloor .
\]
The exponent of $Y/\prod p_\nu$ in our units is in $[L_0,U_0]$,
so Lemma~\ref{lem:cofactor} applies uniformly.
The sum of reciprocals of primes in bin $i$ tends to
$\log(1+d/t_i)\ge M_i/s_0$, by Mertens' theorem and convexity
of $1/x$. Equal primes cost $o(1)$ by the sum of inverse squares
above $X^{10^{-6}T}$. Dividing by the factorials of the
multiplicities $m_j$ of each bin gives the lower bound
\begin{equation}\label{eq:list}
            \frac{C_0\prod_{\nu=1}^k M_{i_\nu}}
                         {s_0^{k+1}\prod_j m_j!}
\end{equation}
for the contribution to the lower density. The number of lists
does not depend on $X$.

With common denominator $120s_0^6$ the sums of
\eqref{eq:list} have the following numerators. The integer
calculation is given in Appendix~\ref{app:count}.
\begin{center}
\small
\begin{tabular}{crr}
\toprule
$k$ & Case 0 & Case 1\\ \midrule
\multicolumn{3}{c}{Row 1}\\
2 &199374932811216097500000000000000000&35321293007000895000000000000000000\\
3 &363793324159907370299075000000000000&78546095491070142841665000000000000\\
4 &184653517635293658924312893257500000&26789296920109996777794730032500000\\
5 &59343926870976193750647786294143502&10600306849811941001836168070325118\\
\midrule
\multicolumn{3}{c}{Row 2}\\
2 &188740647905885265000000000000000000&29482347826634325000000000000000000\\
3 &377339698937826215529165000000000000&60267131010870183919180000000000000\\
4 &188404949458660728608351700855000000&23932238424909854042583158132500000\\
5 &60321410215255553118186528547690652&9398707698407779257553387211758829\\
\bottomrule
\end{tabular}
\end{center}
The respective lower bounds are
\begin{align*}
     \frac{958422693745386296095331577654468620}
          {1875000000000000000000000000000000000}&>0.511,\\
     \frac{937887131478449904475019774746949481}
          {1875000000000000000000000000000000000}&>0.5002.
\end{align*}
Omitting $l\le Y/\LL$ and the exceptional moduli for the two
families does not change either lower bound. This proves
Theorem~\ref{th:main}.

\appendix
\section{Checking positivity and the integral}\label{app:weight}

The two verbatim blocks in the source \texttt{programs.tex}
are complete programs. Save the first as \texttt{weight.py}
and run \texttt{python3 weight.py} with the standard library.
The three outputs are the count of grid points, the minimum
of $240H$ and the rational bound in \eqref{eq:two}.
In \texttt{upper}, each vertex carries its two coordinates
and its interpolated value of $G$. Intersecting an edge with a
line interpolates all three entries by the same fraction.

{\small
\begin{verbatim}
"""Exact checks for the upper-bound weight, Python 3 standard library."""
from fractions import Fraction as Q
from itertools import product

rows = [(), (2,), (4,2), (1,2,4), (1,4,7,14),
        (3,6,9,13,0), (5,6,0,0,0,0)]

def node(i,j):
    if i == j:
        return 0
    return rows[i][j] if i > j else -rows[j][i]

# Arguments are in units of 1/144, values in units of 1/240.
def interp(k,x):
    i,j = min(k//24,5), min(x//24,5)
    r,s = k-24*i, x-24*j
    if r+s <= 24:
        return ((24-r-s)*node(i,j) + r*node(i+1,j)
                + s*node(i,j+1))
    return ((r+s-24)*node(i+1,j+1) + (24-r)*node(i,j+1)
            + (24-s)*node(i+1,j))

def minimum():
    count, best = 0, 240
    for k in range(145):
        bound = (288-k)//2
        a = [interp(k,i) for i in range(bound+1)]
        for x in range(bound+1):
            for y in range(x,bound+1):
                z = 288-2*k-x-y
                if y <= z <= bound:
                    best = min(best,240+a[x]+a[y]+a[z])
                    count += 1
    return count, best

def clip(vertices, f):
    result = []
    for p,r in zip(vertices,vertices[1:]+vertices[:1]):
        a,b = f(p),f(r)
        if a >= 0:
            result.append(p)
        if a*b < 0:
            result.append(tuple((a*v-b*u)/(a-b) for u,v in zip(p,r)))
    return result

def integrate(t):
    # Interpolate three affine functions on one triangle.
    # Barycentric moments for one of each, two alike or three alike.
    a,b,c = t
    area = abs((b[0]-a[0])*(c[1]-a[1])-(b[1]-a[1])*(c[0]-a[0]))/2
    total = Q(0)
    for i,j,h in product(range(3),repeat=3):
        m = [0,6,2,1][len({i,j,h})]
        k,x,_ = t[i]
        total += m*min(2-2*k-x,k+x)*(1-t[j][0]/5)*(1+3*t[h][2])
    return area*total/60

def upper():
    total = Q(0)
    for i,j,r in product(range(6),range(6),range(2)):
        vertices = [(i+r,j+r),(i,j+1),(i+1,j)]
        p = [(Q(a,6),Q(b,6),Q(node(a,b),10)) for a,b in vertices]
        p = clip(p,lambda z: 2-2*z[0]-z[1])
        p = clip(p,lambda z: 2-z[0]-2*z[1])
        for sign in (-1,1):
            v = clip(p,lambda z: sign*(2-3*z[0]-2*z[1]))
            for h in range(2,len(v)):
                total += integrate([v[0],v[h-1],v[h]])
    return Q(7,135)*total

if __name__ == "__main__":
    count,low = minimum()
    cost = upper()
    print(count, low, cost)
    assert low == 0
    assert cost == Q(10412017,1049760000) < Q(1,100)
\end{verbatim}
}

\section{Reproducing the lower density bound}\label{app:count}

Save the second block as \texttt{majority.cpp}. With GCC
supporting signed 128-bit integers use

\smallskip
\noindent\texttt{g++ -O3 -std=c++17 -fopenmp majority.cpp -o majority}\\
\texttt{OMP\_NUM\_THREADS=3 ./majority}
\smallskip

\noindent Omitting the OpenMP option gives a serial calculation.
Set \texttt{row=1} or \texttt{row=2} before compilation.
Each initial bin has a separate accumulator. The output consists
of the four numerators for case 0, the four for case 1 and
the total fraction. The exit test checks the respective strict
inequalities in \eqref{eq:rows} by integer arithmetic.

The prefix sums in \texttt{build} implement \eqref{eq:rec}
in units of $10^{-12}$. The program stores $C_0$ in the array
\texttt{residual[i][k][s]} when the last index is $i$, the list length is $k$
and the sum of indices is $s$. In \texttt{visit}, \texttt{run}
counts the occurrences of the last bin and \texttt{mult} equals
$\prod_j m_j!$. The subset sums in the first $2^k$ entries
are unchanged on return from a deeper call. The test with
\texttt{max\_count-k} prunes a branch when even the largest
possible sum of lower endpoints cannot reach $W_0$ in
case 0 or $100041$ in case 1. The test before the loop over
\texttt{free} in \texttt{good} uses
$5(b(R')-99970)<a(H')<w_*$ whenever the second common test
can succeed.

All indices and endpoints fit in signed 32-bit integers.
Prefix sums are at most $500010\cdot10^{12}$, and their
intermediate sums fit in signed 64-bit integers. All $M_i,C_0$
are at most $s_0$. Each partial sum after scaling is bounded by
$120s_0^6<2^{127}$ because the lower bounds are disjoint and
nonnegative.

{\small
\begin{verbatim}
// An integer lower bound for the proportion of admissible moduli.
#include <algorithm>
#include <array>
#include <cassert>
#include <cstdint>
#include <iostream>
#include <string>
#include <vector>

using Wide = __int128_t;
using I = std::int64_t;
constexpr int row=1;
constexpr int width=row==1?500:350, threshold=row==1?71520:77500;
constexpr int gap=row==1?357100:366100;
constexpr int max_count=5, start=950, n=(119000-start)/width;
constexpr int stop=start+width*n, level=500010, scale=500000;
constexpr I prec=1000000000000;
constexpr int M=1<<max_count, factorial=120;
constexpr Wide power(int m) {return m ? scale*power(m-1) : 1;}
constexpr Wide denominator=factorial*power(max_count+1);
std::string decimal(Wide x) {
    return (x<10 ? "" : decimal(x/10))+std::to_string(int(x%10));
}
int mass[n], residual[n][max_count+1][n*max_count];

int mode;
void build(int i) {
    const int t=start+i*width;
    mass[i]=I(2)*width*scale/(2*t+width);
    std::vector<I> prefix(level+1), small(level+1);
    if (t+width>37800) return;
    // mode zero admits no prime above gap. Mode one requires one.
    for (int j=0; j<level; ++j) {
        I s=prec, value=prec;
        if (j>=t) {
            s=(small[j]-small[j+1-t])/(j+1);
            value=(prefix[j]-prefix[j+1-t]+prefix[std::max(0,j-stop)]
                   -prefix[std::max(0,j+1-gap)])/(j+1);
        }
        small[j+1]=small[j]+s;
        if (mode)
            value=j<=gap? 0 : (prefix[j]-prefix[j+1-t]+small[j-gap])/(j+1);
        assert(value>=0 && value<=prec);
        prefix[j+1]=prefix[j]+value;
    }
    for (int k=2; k<=max_count; ++k)
        for (int s=k*i; s<=k*(n-1); ++s) {
            const int right=level-k*start-s*width, left=right-k*width;
            if (left<=0) continue;
            I bound=prec;
            for (int j=left; j<right; ++j)
                bound=std::min(bound,prefix[j+1]-prefix[j]);
            residual[i][k][s]=bound/(prec/scale);
        }
}

// At depth k the first 2^k entries are all subset sums of bin endpoints.
struct Search {
    std::array<int,M> a{}, b{};
    std::array<Wide,max_count+1> value{};
    bool good(int full) const {
        int w=0;
        for (int d=1; d<=full; ++d)
            if (b[d]<99970) w=std::max(w,a[d]);
        if (!mode && w>=threshold) return true;
        // Sufficient tests from the earlier asymptotic formula.
        for (int r=1; r<=full; ++r) {
            if (a[r]<=100040 || b[r]>140000) continue;
            for (int e=(r-1)&r; e; e=(e-1)&r) {
                int d=r^e;
                for (int j=0; j<=2; ++j)
                    if (w>(j+1)*b[e]+60 && 5*(99970-b[d])>(3-j)*b[e])
                        return true;
            }
            if (5*(b[r]-99970)>=w) continue;
            int free=full^r;
            for (int g=free; g; g=(g-1)&free)
                if (5*(b[r]-99970)<a[g] && w>b[g]+60) return true;
        }
        return false;
    }
    void visit(int i,int k,int s,int run,int mult,Wide weight) {
        const int lo=start+i*width, hi=lo+width, bit=1<<(k-1), full=2*bit-1;
        if (k==max_count && (hi>37800 || residual[i][k][s]==0)) return;
        for (int x=0; x<bit; ++x) {
            a[bit+x]=a[x]+lo;
            b[bit+x]=b[x]+hi;
        }
        if (a[full]+(max_count-k)*lo<(mode?100041:threshold)) return;
        if (b[full]>=level-mode*gap) return;
        bool accepted=hi<=37800 && k>=2 && good(full);
        if (accepted)
            value[k]+=weight*residual[i][k][s]*(factorial/mult);
        if (k==max_count) return;
        // A smaller bin would have been covered already. Extending the
        // last bin is always allowed since the residual excludes that bin.
        if (!accepted)
            for (int j=0; j<i; ++j)
                visit(j,k+1,s+j,1,mult,weight*mass[j]);
        visit(i,k+1,s+i,run+1,mult*(run+1),weight*mass[i]);
    }
};

Wide evaluate() {
    #pragma omp parallel for schedule(dynamic)
    for (int i=0;i<n;++i) build(i);
    std::array<Search,n> work{};
    #pragma omp parallel for schedule(dynamic)
    for (int i=0;i<n;++i)
        work[i].visit(i,1,i,1,1,mass[i]);
    Wide total=0;
    for (int k=2;k<=max_count;++k) {
        Wide partial=0;
        for (auto& obj : work) partial+=obj.value[k];
        partial*=power(max_count-k);
        std::cout << k << "  " << decimal(partial) << '\n';
        total+=partial;
    }
    return total;
}

int main() {
    Wide total=0;
    for (mode=0; mode<2; ++mode) total+=evaluate();
    std::cout << decimal(total) << " / " << decimal(denominator) << '\n';
    return !(total>(row==1?5110:5002)*(denominator/10000));
}
\end{verbatim}
}

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in developing
the arguments, writing the manuscript and programs, checking
the references and conducting internal reviews. The programs
check the proposed pair weight and the count of moduli.
The supplementary file \texttt{Fifths.lean} on Zenodo verifies
Lemma~\ref{lem:sizes}, the implication from the projection
inequalities to \eqref{eq:poly} and the sum of ten weights for
antisymmetric $G$, using Lean 4.35.0. The positivity calculation,
integrals, count of moduli, analytic estimates and theorems
about primes remain outside this formalisation. The mathematical
arguments are proposed proofs. No part is claimed to have been
verified and understood by a human.

\end{document}